\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=22pt,headsep=8mm,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amsthm,amssymb,mathtools,booktabs}
\usepackage{xcolor,fancyhdr}
\definecolor{accent}{HTML}{15595C}
\definecolor{ink}{HTML}{172D40}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
pdftitle={A sharp endpoint inequality for terminating hypergeometric polynomials},
pdfauthor={Mingon Kim}]{hyperref}
\renewcommand{\headrulewidth}{0.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{accent!45}\leaders\hrule height \headrulewidth\hfill}}
\newtheoremstyle{print}{8pt}{7pt}{\itshape}{}{\color{accent}\bfseries}{.}{.5em}{}
\theoremstyle{print}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\coef}[1]{[z^{#1}]}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\title{A sharp endpoint inequality for terminating hypergeometric polynomials}
\author{Mingon Kim}
\date{28 December 2026}
\begin{document}
\thispagestyle{plain}
\makeatletter
\noindent{\color{accent}\small\textsc{Classical analysis}\hfill \@date}\par
\vspace{3mm}
\noindent{\color{ink}\LARGE\bfseries\raggedright\hyphenpenalty=10000 \@title\par}
\vspace{3mm}
\noindent\textbf{\@author}\quad Independent researcher, Busan, Republic of Korea\hfill
{\small\href{https://orcid.org/0009-0004-3573-9929}{0009-0004-3573-9929}}\par
\makeatother
\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\begin{abstract}\noindent
We determine the minimum of the Chebyshev expansion associated with the
boundary modulus of a family of terminating hypergeometric polynomials of
odd degree. Throughout the open parameter range the left endpoint is the
unique minimizer, even when the minimum is negative. We obtain a sharp
uniform lower bound for the normalized secant slope on the entire half-line
to the right of that endpoint. The same bound holds for a mixed correlation
of two different degrees. Reversing one index converts the correlation into
a weighted sum of iterated partial sums. From the fourth iteration onward all
coefficients are nonnegative. A common sum of squares controls the earlier
terms and yields the optimal constant.
\end{abstract}
\noindent{\small\textit{MSC 2020.} 33C05, 33C45, 30C45.\quad
\textit{Keywords.} Chebyshev polynomials, endpoint inequalities.}
\section{The question and the bound}
Write $(b)_j=b(b+1)\cdots(b+j-1)$, with $(b)_0=1$. For $1<\alpha\le2$ put
\[
 P_{\alpha,n}(z)=\sum_{j=0}^n c_jz^j,\qquad
 c_j=\frac{(-\alpha)_j(-n)_j}{(1-\alpha-n)_j\,j!},\qquad
 A=-c_1=\frac{\alpha n}{n+\alpha-1}.
\]
Let $U_j$ be the Chebyshev polynomial of the second kind, with
$U_j(\cos\theta)=\sin((j+1)\theta)/\sin\theta$ and endpoints taken by continuity.
Following Dencil \cite[pp.~9, 23]{dencil}, set
\begin{equation}\label{def}
 Q_{\alpha,n}(x)=\sum_{k=1}^{n-1} b_k U_{k-1}(x),\qquad
 b_k=-k\sum_{j=1}^{n-k}c_jc_{j+k}.
\end{equation}
The sum starts at $1$. The correlations give
$\frac{d}{d\theta}|P_{\alpha,n}(e^{i\theta})-1|^2=2\sin\theta\,Q_{\alpha,n}(\cos\theta)$.

\begin{theorem}\label{main}
For odd $n\ge3$, $1<\alpha<2$ and $x\ge-1$,
\begin{equation}\label{result}
 \boxed{\qquad \frac{Q_{\alpha,n}(x)-Q_{\alpha,n}(-1)}{1+x}
 >2 A(n-\alpha)c_n .\qquad}
\end{equation}
At $-1$ the quotient means $Q'_{\alpha,n}(-1)$. The constant $2$ is optimal.
Thus $-1$ is the unique minimizer on $[-1,\infty)$. At $\alpha=2$ the polynomial
$Q_{\alpha,n}$ is constant.
\end{theorem}

Dencil \cite[Theorems 19.1 and 23.1]{dencil} classified when $Q_{\alpha,n}$ is
nonnegative on $[-1,1]$. Conjecture 24.1 of \cite[p.~42]{dencil} asks whether its
minimum is attained at $-1$, even if negative. Section~5 proves this with a
preliminary constant $11/126$. Appendix~\ref{sharp} proves the sharp bound
\eqref{result}, also for the extension in Section~6.

\newpage
\section{The kernel and its first four partial sums}
Fix $x\ge-1$. Put $R=1-2xz+z^2$ and introduce the formal series
\[
 S_0(z)=\sum_{k\ge1}\frac{U_{k-1}(x)-(-1)^{k-1}k}{2(1+x)}z^k
       =\frac{z^2}{(1+z)^2 R},\qquad
 S_j(z)=\frac{S_0(z)}{(1-z)^j},\quad s_{j,r}=\coef{r}S_j(z).
\]
The rational expression follows by subtracting $z/(1+z)^2$ from $z/R$.
It gives the polynomial continuation at $x=-1$. Take $s_{j,r}=0$ for $r<2$.

\begin{lemma}\label{kernels}
For even $r\ge2$ one has
\begin{align}
 s_{1,r}&\ge\tfrac12,\qquad s_{2,r-1}\ge-\tfrac12 s_{1,r},\label{half}\\
 s_{j,r}&\ge0,\qquad s_{j,r}+s_{j,r-1}\ge0 \quad(j=1,2,3).\label{pairs}
\end{align}
For $j\ge4$ one has $s_{j,r}\ge0$ at every index.
\end{lemma}
\begin{proof}
Write $r=2p$ and $u_i=U_i(x)$. The identities
$\sum_{a=0}^i U_{2a}=u_i^2$ and $\sum_{a=1}^i U_{2a-1}=u_{i-1}u_i$ $(i\ge1)$
follow by summing sines on the unit circle and then by polynomial identity.
Since $S_2=z^2/((1-z^2)^2R)$,
\[
 s_{2,2p}=\sum_{i=0}^{p-1}u_i^2,\qquad
 s_{2,2p-1}=\sum_{i=1}^{p-1}u_{i-1}u_i .
\]
Consequently
\[
 2(s_{2,2p}\pm s_{2,2p-1})=
 u_0^2+u_{p-1}^2+\sum_{i=1}^{p-1}(u_i\pm u_{i-1})^2 \ \ge 1.
\]
The minus sign gives $s_{1,2p}\ge1/2$. The plus sign gives the other
inequality in \eqref{half}. Also $s_{1,2p}+s_{1,2p-1}
=s_{2,2p}-s_{2,2p-2}=u_{p-1}^2$, and $s_{3,2p}$ is a sum of the nonnegative
pairs for $j=2$.

Put $P_r=s_{3,r}+s_{3,r-1}$. Then
$P_r-P_{r-2}=s_{2,r}+2s_{2,r-1}+s_{2,r-2}$.
For $r=2p$ this is $2(s_{2,2p}+s_{2,2p-1})-u_{p-1}^2\ge1$.
For $r=2p+1$ use $u_{i-1}+u_{i+1}=2xu_i$, with $u_{-1}=0$, to get
\[
 P_{2p+1}-P_{2p-1}
 =2\sum_{i=0}^{p-1}u_i^2+\sum_{i=0}^{p-1}u_i(u_{i-1}+u_{i+1})
 =2(1+x)\sum_{i=0}^{p-1}u_i^2\ge0 .
\]
Since $P_0=P_1=0$, all $P_r$ are nonnegative. Finally
$s_{4,r}-s_{4,r-2}=P_r$. Thus $S_4$ and all further partial sums have
nonnegative coefficients.
\end{proof}

Four is the first possible uniform order. In fact $s_{j,3}=2x-2+j$, which
is negative at $x=-1$ for every $j<4$.

For later use, if $W(z)=\sum w_\ell z^\ell$ has nonnegative nonincreasing
coefficients, then at even $r\ge2$ each pair
$w_{2i}s_{j,r-2i}+w_{2i+1}s_{j,r-2i-1}$ is nonnegative for $j=1,2,3$.
At odd $r$ the same pairing starts after $w_0s_{j,r}$.

\newpage
\section{Two decreasing sequences}
Throughout the proof let $1<\alpha<2$, $t=\alpha-1$, $m=n-1$, and set
\[
 q_j=\frac{(-\alpha)_j}{j!},\qquad h_j=\frac{(\alpha)_j}{j!},
 \qquad g_j=\frac{(t)_j}{j!}.
\]
Then $q_1=-\alpha$, $q_j>0$ for $j\ge2$, and $c_j=q_jh_{n-j}/h_n$.
We use the normalized coefficients of the first factor in each correlation,
\[
 C(z)=\sum_{s=0}^m C_sz^s,\qquad C_s=-c_{s+1}/A,\qquad
 C_0=1,\quad C_s=-p_s\lambda_s\quad (s\ge1),
\]
where $p_s=q_{s+1}/\alpha$ for all $s\ge1$ and $\lambda_s=h_{m-s}/h_m$ for $0\le s\le m$.
Extend $\lambda_s$ by zero for $s>m$. These weights decrease from $1$ to $0$.
Define
\begin{equation}\label{sequences}
 \D(z)=(1-z)^{-t} C(z),\qquad
 \E(z)=(1-z)^{-t}\big(t C(z)-zC'(z)\big).
\end{equation}

\begin{lemma}\label{decrease}
The coefficients $D_\ell,E_\ell$ of $\D,\E$ are nonnegative and nonincreasing.
Moreover $D_0=1$, $E_0=t$, and
\begin{equation}\label{first}
 1-D_1=1-t+\frac{tm}{2(m+t)}>\frac{m}{2(m+1)} .
\end{equation}
\end{lemma}
\begin{proof}
First replace all $\lambda_s$ (including those beyond $m$) by $1$ and
use a star for the resulting series. Then
\[
 C^*=\frac{1-(1-z)^\alpha}{\alpha z},\qquad
 \D^*=\frac{(1-z)^{-t}-(1-z)}{\alpha z},\qquad
 \E^*=\alpha\D^*-1 .
\]
Thus $D_\ell^*=g_{\ell+1}/\alpha$ and $E_\ell^*=g_{\ell+1}$ for $\ell\ge1$.
Both sequences decrease, including their first step from $1$ and $t$.
For $\E$, the coefficients before multiplication by $(1-z)^{-t}$ are
$\lambda_s e_s$, where $e_0=t$, $e_s=(s-t)p_s>0$ for $s\ge1$.
In $E_\ell-E_{\ell-1}$ the contribution at $s=\ell$ is positive or zero,
whereas all earlier contributions are nonpositive since $g_j$ decreases.
Replacing each weight by $\lambda_\ell$ therefore gives the upper bound
$\lambda_\ell(E_\ell^*-E_{\ell-1}^*)\le0$.

Next, $D_\ell-D_\ell^*=\sum_{s=1}^\ell p_s(1-\lambda_s)g_{\ell-s}\ge0$.
For $\ell\ge2$ this correction grows by at most $p_\ell$ in one step. Indeed,
only the new summand can increase it. For these indices
\[
 \frac{p_\ell}{D_{\ell-1}^*-D_\ell^*}
 =\frac{\alpha}{1-t}\prod_{j=1}^{\ell-1}\frac{j-t}{j+t}\le1,
\]
where the $j=1$ factor cancels the prefactor. Finally $D_1=t-p_1\lambda_1$
gives \eqref{first}, since $p_1=t/2$ and $0<t<1$.
\end{proof}

\newpage
\section{Reversing the correlations}
The following identity explains why repeated partial sums appear. Define
\[
 I_0=1,\qquad I_{i+1}=\frac{\alpha+i}{m-t-i} I_i\quad(0\le i\le m-2),
 \qquad W_i(z)=h_i\left(I_i\D(z)+\frac{I_{i+1}}{\alpha}\E(z)\right).
\]
All $W_i$ have nonnegative nonincreasing coefficients by Lemma~\ref{decrease}.
Set $B=A(m-t)c_n>0$.

\begin{lemma}\label{decomp}
As a polynomial identity in $x$,
\begin{equation}\label{formula}
 \frac{Q_{\alpha,n}(x)-Q_{\alpha,n}(-1)}{2(1+x)B}
 =\sum_{i=0}^{m-2} \coef{m-i}\big(W_i(z)S_{i+1}(z)\big).
\end{equation}
\end{lemma}
\begin{proof}
Write $J_r=\sum_{i=0}^r\binom ri I_i$ and
$K_r=\sum_{i=0}^r\binom ri I_{i+1}$ for $0\le r\le m-2$. If
$u^{\underline r}=u(u-1)\cdots(u-r+1)$, then
\[
 J_r=\frac{(m+1)^{\underline r}}{(m-t)^{\underline r}},\qquad
 K_r=\frac{\alpha}{m-t-r}J_r.
\]
For example, take $Y$ with density proportional to $y^{m-t}(1-y)^t$ on $(0,1)$.
The beta integral gives $I_i=\mathbb E[((1-Y)/Y)^i]$, whence
$J_r=\mathbb E[Y^{-r}]$ and $K_r=\mathbb E[(1-Y)Y^{-r-1}]$.
These moments are finite in the stated ranges.

Fix $k\ge2$ and $s\ge0$ with $k+s\le m$. Put $r=m-k-s$. The key cancellation is
\begin{equation}\label{cancel}
 J_r+\frac{t-s}{\alpha}K_r
 =\frac{k}{m-t-r}J_r
 =\frac{k q_{m-r+1}}{(m-t)q_{m+1}}.
\end{equation}
The last equality uses $q_{j+1}/q_j=(j-\alpha)/(j+1)$ for $j\ge2$.
In particular, the multiplier $k$ in the correlation is recovered by
combining two moments. This lets their generating functions be summed
separately.

Let $b_k$ be as in \eqref{def}. Substituting $c_{k+s+1}=q_{m-r+1}h_r/h_n$ gives
\[
 \frac{b_k}{B}=\sum_{s+r=m-k} C_s h_r
 \sum_{i=0}^r\binom ri\left(I_i+\frac{t-s}{\alpha}I_{i+1}\right).
\]
Now $\sum_{r\ge i}h_r\binom ri z^r=h_i z^i(1-z)^{-\alpha-i}$.
Summing first over $r$ absorbs $(1-z)^{-t}$ into \eqref{sequences} and leaves
\[
 \frac{b_k}{B}=\coef{m-k}\sum_{i=0}^{m-2}
 \frac{z^i W_i(z)}{(1-z)^{i+1}}.
\]
Multiply by $s_{0,k}$ and sum over $2\le k\le m$. The omitted term $k=1$
vanishes in the endpoint difference. This proves \eqref{formula}.
\end{proof}

\newpage
\section{The minimum and a preliminary bound}
Write $H(x)$ for the left side of \eqref{formula}. We will show
$H(x)>11/252$ on $[-1,\infty)$, including the continued value at $-1$.
Put $T=s_{1,m}\ge1/2$.

\paragraph{Isolating the only possible loss.}
For $i\ge3$ all coefficients in the product in \eqref{formula} are nonnegative.
For $i=0$ pair the coefficients as on page~2. In the first pair we can keep
the difference of the weights times $T$. The resulting lower bound is
\[
 (1-D_1)T+\frac{I_1}{\alpha}(E_0-E_1)T
 > \frac{m}{2(m+1)}T.
\]
This proves the claim if $m=2$. If $m\ge4$, the $i=1$ term has odd index.
Leaving its first coefficient alone and pairing the rest gives the lower bound
\[
 c\,s_{2,m-1},\qquad c=W_1(0)=
 \frac{\alpha(m\alpha-1)}{(m-t)(m-t-1)}.
\]

The $i=2$ term has even index and is nonnegative. More precisely, set
\[
 M=\min\{s_{3,m-2},\,s_{3,m-2}+s_{3,m-3}\},\qquad
 L_2=h_2 I_2=\frac{\alpha^2(\alpha+1)^2}{2(m-t)(m-t-1)}.
\]
The first pair is at least $W_2(0)M\ge L_2M$, since its second weight lies
between $0$ and $W_2(0)$. We have proved
\begin{equation}\label{three}
 H(x)>\frac{m}{2(m+1)}T+c\,s_{2,m-1}+L_2 M.
\end{equation}

\paragraph{All even $m\ge8$.}
Here $c\le 4/(m-1)+6/((m-1)(m-2))\le5/7$ by $1<\alpha<2$.
From \eqref{half} and \eqref{three},
\[
 H(x)>\left(\frac49-\frac5{14}\right)T\ge\frac{11}{252}.
\]

\paragraph{The two remaining degrees.}
For $m=4,6$ the coefficient of $T$ in \eqref{three} is at least $2/5$.
The ratio
\[
 \frac{c^2}{L_2}=
 \frac{2}{(m-t)(m-t-1)}\left(\frac{m\alpha-1}{\alpha+1}\right)^2
 \le\frac{2(2m-1)^2}{9(m-1)(m-2)}
\]
is bounded by inserting $\alpha=2$ since the fraction in parentheses increases.
Thus $L_2\ge c^2/2$ for $m=4$, and $L_2\ge 2c^2/3$ for $m=6$.

\newpage
\noindent The required low coefficients follow directly from $S_j$.
\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{ccccc}
\toprule
$m$ & $T$ & $s_{2,m-1}$ & $s_{3,m-2}$ & $s_{3,m-3}$\\
\midrule
$4$ & $4x^2-2x+1$ & $2x$ & $1$ & $0$\\
$6$ & $16x^4-8x^3-4x^2+2$ & $8x^3$ & $4x^2+2x+2$ & $2x+1$\\
\bottomrule
\end{tabular}
\end{center}
If $x\ge0$, both rows give $H(x)>(2/5)T\ge1/5$.
Assume $-1\le x\le0$. For $m=4$ we have $T\ge 5x^2+1$ and $M=1$. Hence
\[
 H(x)>\tfrac25+2x^2+2cx+\tfrac12 c^2
      =\tfrac25+\tfrac12(2x+c)^2.
\]
For $m=6$ the two candidates for $M$, after subtracting $3x^2$, are
$(x+1)^2+1$ and $(x+1)(x+3)$. Thus $M\ge3x^2$. Also
$T-20x^4=2-4x^2(x+1)^2\ge7/4$, since $|x(x+1)|\le1/4$. This gives
\[
 H(x)>\tfrac7{10}+8x^4+8cx^3+2c^2 x^2
      =\tfrac7{10}+2x^2(2x+c)^2 .
\]
Thus multiplying by $2B$ proves \eqref{result} with $11/126$ in place of $2$. At $\alpha=2$ we have $c_j=0$ for $j\ge3$, so
\eqref{def} reduces to the constant $A c_2$. \hfill$\square$

\section{An extension to two different degrees}
The proof gives the following additional statement. For fixed odd $n\ge3$ let
$N\ge n$ be any integer. Write $c_j^{(d)}$ for the coefficient at degree $d$
with the same $\alpha$, and replace the coefficients in \eqref{def} by
\[
 b_k^{(N,n)}=-k\sum_{j=1}^{n-k}c_j^{(N)}c_{j+k}^{(n)} .
\]
Then Theorem~\ref{main} holds for this polynomial with $A=-c_1^{(N)}$ and
$c_n=c_n^{(n)}$. Indeed, only the first factor defining $C_s$ changes.
Its weights now equal $h_{N-1-s}/h_{N-1}$ for $0\le s\le m$, followed by
zero. They still decrease, and $\lambda_1=(N-1)/(N-1+t)\ge m/(m+t)$
gives $1-D_1=1-t+t\lambda_1/2$. Thus the middle expression in \eqref{first} becomes a lower bound. The remaining estimates are unchanged.
The larger degree enters only in the unshifted factor.

\medskip
\noindent{\small\textbf{Method and contributions.}
Rubinstein's account \cite[\S\S 8--10]{rubinstein} of iterating a transformation
before estimating a loss motivated the partial sums here. The proof uses no
hypothesis about zeta functions. Mingon Kim set the research direction and
checked and understood part of the proof. OpenAI Codex selected the conjecture,
searched the literature, developed the proof and wrote the manuscript and
verification code. Lean verifies the reduced inequalities assuming the
kernel identities and weight conditions. The analytic proof is self-contained.}

\newpage
\appendix
\section{The optimal constant, including unequal degrees}\label{sharp}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
We must show $H(x)>1$. For $n=3$ the quotient is $4A c_3$, so
$H=2/(2-t)>1$ tends to $1$ as $t\downarrow0$. This also proves optimality.

\paragraph{Retaining a common sum of squares.}
For $m=2p\ge4$ set $Y=s_{2,2p-1}$, $Z=s_{2,2p}$, $L=L_2$ and
$d=1-(p+1)t/(2p+1)$. In \eqref{three} we can keep $d$ in place of the
smaller $m/(2(m+1))$, since $1-D_1\ge1-t+tm/(2(m+t))>d$. Thus
\begin{equation}\label{save}
 H>dT+cY+LM,\qquad T=Z-Y,\qquad Y\ge\tfrac12-Z,\qquad M\ge(p-1)/2 .
\end{equation}
Indeed $s_{3,2p-2}$ sums $p-1$ pairs of size at least $1/2$, and
$P_{2p-2}\ge p-1$ by the even recurrence on page~2.

We have $Z\ge p/2$. To see this, write $u_i=U_i(x)$, $u_{-1}=0$.
The recurrence gives $u_i^2+u_{i-1}^2-2xu_iu_{i-1}=1$. On summing,
$2Z=p+u_{p-1}^2+2xY$. Here $xY\ge0$ since
$a_j=\sum_{i=1}^j u_{i-1}u_i$ satisfies $a_0=0$, $a_1=2x$ and
$a_j-a_{j-2}=2xu_{j-1}^2$ for $j\ge2$, with $Y=a_{p-1}$.

Also $T\ge b=(p-1/4)/4$. For $x\le0$ this follows from $Y\le0$.
For $0\le x\le1$, summing the first $2p$ terms of $S_0$ using the two finite sums on page~2 gives
\[
 2(1+x)T=p+u_{p-1}^2+u_{p-1}u_p .
\]
Since $(u_p-xu_{p-1})^2=1-(1-x^2)u_{p-1}^2\le1$, the last two terms
are at least $(1+x)u_{p-1}^2-|u_{p-1}|\ge-1/4$. For $x\ge1$, induction
gives $u_i-u_{i-1}\ge1$, so $2T\ge1+u_{p-1}^2\ge1+p^2$.

\paragraph{All $p\ge4$ with $c\ge d$.}
Here $c\le5/7<2d$ and $c^2/L\le25/21<6/5$ by Section~5
(the upper bound there decreases for $m\ge8$). In particular
\[
  L-c\ge\tfrac56 c^2-c=\tfrac56(c-\tfrac35)^2-\tfrac3{10}.
\]
The importance of the common term $Z$ can now be seen directly. Since
$c-d\ge0$ and $2d-c>0$,
\[
 dT+cY=dZ+(c-d)Y\ge (2d-c)Z+(c-d)/2 .
\]
Inserting this in \eqref{save} and using $d\ge4/9$ gives
\[
 H>(2d-c)\frac p2+\frac{c-d}2+\frac{p-1}2 L
 \ =\ \frac{2p-1}2d+\frac{p-1}2(L-c).
\]
The right side is at least
\[
 \frac{2(2p-1)}9-\frac{3(p-1)}{20}
 \ \ge\ \frac{199}{180}>1.
\]

\newpage
\paragraph{All $p\ge4$ with $c\le d$.}
Using $dT+cY=(d-c)T+cZ$ and $p/2>2b$ gives
\[
 H>b(d+c)+\tfrac{p-1}{2}L,\qquad
 c\ge\frac{\alpha^2}{2p},\quad L\ge\frac{\alpha^2}{p(2p-1)}.
\]
The last inequalities follow by bounding $(m-t)(m-t-1)$ above by $m(m-1)$
and using $m\alpha-1\ge(m-1)\alpha$. Since $d\ge1-5t/9$, for $p\ge5$ we obtain
\[
 H>\frac{19}{16}\left(1-\frac{5t}9+\frac{(1+t)^2}{10}\right)
 \ge\frac{361}{360},
\]
where $b$ and $b/p$ increase with $p$ and the bracket decreases with $t$.
For $p=4$ we have $b=15/16$ and $b/8+3/56>1/6$. Consequently
\[
 H>\tfrac{15}{16}(1-5t/9)+(1+t)^2/6=(53-9t+8t^2)/48>1 .
\]

\paragraph{The case $p=3$.}
The table on page~6 gives $M\ge7/4$, $Z=16x^4-4x^2+2\ge7/4$ and
\[
 T=(4x^2-x-3/4)^2+(x-3/4)^2+7/8\ge7/8 .
\]
If $c\le d$, use $(d-c)T+cZ$ again to obtain
\[
 H>\tfrac78(d+c+2L)\ge\tfrac78(1-4t/7+3(1+t)^2/10)>1.
\]
If $c>d$ and $x\ge0$ then $Y\ge0$, so
$H>\tfrac74(d+L)\ge\tfrac74(1-4t/7+(1+t)^2/15)>1$.

For $-1\le x\le0$, recall $T\ge7/4+20x^4$, $Y=8x^3$ and $M\ge3x^2$.
Put $q=4c^2/(15d)$. From $d\ge3/7$ and $c^2/L\le121/90$ we have
$q\le(28/45)(121/90)L<21L/25$. Now
\[
 20dx^4+8cx^3+qM\ge20d x^2(x+c/(5d))^2\ge0,\qquad
 H>\tfrac74\big(d+\tfrac4{25}L\big).
\]
As a function of $t$, $L=(1+t)^2(2+t)^2/(2(6-t)(5-t))$ is convex on
$[0,1]$ since each factor is nonnegative, increasing and convex.
Thus $L'(t)\le L'(1)=381/200<2$.
The last bracket decreases to $3/7+(4/25)(9/10)>4/7$.

\paragraph{The case $p=2$.}
Completing the square in \eqref{save} gives
$H>d+L-(c-d)^2/(4d)$. With $v=t/(1-t)>0$, the excess of this lower
bound over $1$ equals
\[
 \frac{375+7885v+43243v^2+99549v^3+112497v^4+62159v^5+13600v^6+92v^7}
 {20(1+v)^2(2v+3)^2(2v+5)(3v+4)^2}>0 .
\]
This is obtained by substituting $d=1-3t/5$ and the expressions for $c,L$
from Section~5. This finishes the proof without a computer-assisted step.
\end{proof}

\newpage
\section{A separate integer check in nine degrees}
For the original equal-degree polynomial with $n=5,7,\ldots,21$,
we give an independent finite check of the inequality $H>1$.
Put $v=t/(1-t)>0$ and $D=(1+v)^n(\alpha)_n>0$. Clear denominators by setting
\[
 f_j(v)=Dc_j=\binom nj
 \prod_{r=0}^{j-1}\!\big(r-1+(r-2)v\big)
 \prod_{r=0}^{n-j-1}\!\big(r+1+(r+2)v\big).
\]
Write $A_k(x)=s_{0,k}$, so $A_1=0$, $A_2=1$ and
$A_{k+1}=2xA_k-A_{k-1}+(-1)^{k-1}k$ for $k\ge2$. Form
\begin{align*}
 F(v,x)
 &=-(1+v)\sum_{k=2}^{n-1} kA_k(x)
       \sum_{j=1}^{n-k} f_j(v)f_{j+k}(v)
      +\big(m+(m-1)v\big)f_1(v)f_n(v)\\
 &=(1+v)D^2 B\,(H(x)-1).
\end{align*}
The sign in the last summand uses $f_1=-DA$. The degrees in $v,x$ are at
most $2n+1$ and $d=n-3$. For $-8\le j\le7$ expand
\[
 F_j(v,w)=(8+8w)^d F\left(v,\frac{j+(j+1)w}{8+8w}\right),
 \qquad F_8(v,w)=F(v,1+w).
\]
For $w\ge0$ the first sixteen maps cover $[-1,1)$, and the last covers
$[1,\infty)$. At $v$-degrees $0$ and $2n+1$ all coefficients vanish.
At the remaining degrees the following table records the number of
coefficients and the minimum over all seventeen maps.
\begin{center}\small
\begin{tabular}{rrr}
\toprule
$n$ & $17(2n)(n-2)$ & Minimum integer coefficient\\
\midrule
5 & 510 & 3840\\
7 & 1190 & 25885440\\
9 & 2142 & 196895784960\\
11 & 3366 & 3138878324736000\\
13 & 4862 & 94826579183271936000\\
15 & 6630 & 4997396447127679795200000\\
17 & 8670 & 430255428444987417899827200000\\
19 & 10982 & 57425378038796155338254765260800000\\
21 & 13566 & 11385913376325967508384094533713920000000\\
\bottomrule
\end{tabular}
\end{center}
To reproduce the table, for each $[v^s]F=\sum_{i=0}^d b_i x^i$, expand
$\sum_i b_i (j+(j+1)w)^i(8+8w)^{d-i}$ for $j<8$, and
$\sum_i b_i(1+w)^i$ for $j=8$. The accompanying \texttt{sharp.py} performs
these operations over the integers. A second implementation,
\texttt{independent.py}, starts from \eqref{def} and the Gauss coefficient ratio.
It recovers the coefficients by exact interpolation and matches all $51\,918$
integers. Their strict positivity for $1\le s\le 2n$ gives $F>0$ for $v>0$,
including $w=0$. This check is supplementary.

\smallskip\noindent\textit{Supplementary material.}
\href{https://mingon-kim.nut40000000.chatgpt.site/papers/dencil-endpoint.zip}{Source, Lean files, Python checks and run log (ZIP).}
\end{document}